\documentclass[11pt]{amsart}
\usepackage{amssymb,mathtools,microtype}
\usepackage[unicode,hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\newcommand{\Q}{\mathbb Q}

\newcommand{\R}{\mathbb R}

\newcommand{\A}{\mathbb A}

\DeclareMathOperator{\GL}{GL}

\DeclareMathOperator{\supp}{supp}

\author{Eren Ercan}
\thanks{\textit{Email address:} \texttt{eren321@gmail.com}}
\date{}
\title[Transport bounds for sparse mixtures]{Multiscale transport bounds for sparse signed mixtures without separation}
\hypersetup{pdftitle={Multiscale transport bounds for sparse signed mixtures without separation},pdfauthor={Eren Ercan}}
\theoremstyle{definition}
\newtheorem*{slateconjecture}{Conjecture}
\newtheorem{slatequestion}{Question}
\begin{document}
\begin{abstract}
For signed sparse mixtures we bound the mass imbalance across every gap by the observation error divided by a product of local distances. The bounds combine in Euclidean norm over many channels. They control partial transport at the sharp collision power, with no separation condition. We prove this for Banach-valued kernels with a divided difference bound, verify it on every Fourier band of positive length, and establish it for mixtures of arbitrarily close translates of automorphic zero divisors.
We prove a lower bound of order $H\log H$ for the cost of matching
two distinct centered automorphic zero divisors on $[T,T+H]$, charging
one per deletion and $\log H$ per unit displacement. The bound holds
in windows as short as $(\log T)^3$. It extends to arbitrary signed
mixtures of up to $H^{1/64}$ labels with a Euclidean lower bound on the
coefficients. Translates of the same divisor have a uniform lower bound
linear in the shift down to arbitrarily small scales. On the vertical
lines of a quartic height zeta function this gives recovery under a
positive fraction of insertions and deletions together with errors on
the scale of the mean spacing.
\end{abstract}
\maketitle
\enlargethispage{2pt}

\section{Sparse mixtures at several collision scales}

We first give an inverse inequality for mixtures and later apply it
to translates of automorphic zero divisors. In statistical mixtures,
strong identifiability gives inverse inequalities involving Wasserstein
distances \cite{HK,HN}. We keep a separate penalty for each gap in the
support. A pair of nearly coincident components can then be resolved in
the presence of several other scales, without inserting the smallest
gap into every bound.

Suppose a signed atomic measure $\eta_j$ on $\R$ is observed in channel
$j$ through a curve $K_j(x)$ in a common real or complex Banach space.
The data are the single vector $Y=\sum_j\int K_j\,d\eta_j$.
Partition the support in each channel at every gap of length at least
one, and suppose each resulting block has at most $m$ nodes, $m\ge2$.
For each block $A$ in its own channel, order the nodes as
$x_1<\cdots<x_s$ and put
\[
 A_i=\eta_j(\{x_1,\ldots,x_i\}),\quad
 d_i=x_{i+1}-x_i,
\]
\[
 P_i=d_i\prod_{l\ne i,i+1}
       \min\{1,\max\{d_i,\operatorname{dist}(x_l,[x_i,x_{i+1}])\}\}.
\]
Let $\mathcal C_p(\eta_j)$ be the minimum cost of a partial matching between positive and negative
mass at cost $\min(1,|x-y|^p)$ per unit, with unit cost for all unmatched
mass on either side. Splitting mass is allowed.

\begin{theorem}\label{th:inverse}
Suppose the vectors $K_j[x_1,\ldots,x_i]$ for all blocks and all prefixes
have the following lower bound for divided differences, with $a>0$:
\[
 \left\|\sum_{A,i} z_{A,i}K_j[x_1,\ldots,x_i]\right\|
 \ge a\left(\sum_{A,i}|z_{A,i}|^2\right)^{1/2}.
\]
Then, with constants depending only on $m$,
\begin{align}
 \sum_A\left(|A_s|^2+\sum_{i<s}|P_i A_i|^2\right)
           &\le C_m\|Y\|^2/a^2,\label{eq:cuts}\\
 \sum_j\mathcal C_{m-1}(\eta_j)^2/b_j'
           &\le C_m\|Y\|^2/a^2,\label{eq:partial}
\end{align}
where $b_j'$ is the number of blocks in channel $j$ and empty channels
are omitted. In particular for two probability measures on a unit
interval with at most $k$ atoms each, observed in one channel, their
$W_{2k-1}^{2k-1}$ is bounded by $C_{2k}\|Y\|/a$ for the difference
observation.
\end{theorem}

\begin{proof}
In each block define the Newton coefficients of its measure by
\[
 z_{A,i}=\int_A\prod_{l<i}(x-x_l)\,d\eta_j(x).
\]
Newton interpolation writes the data as in the hypothesis, and
$z_{A,1}=A_s$. Applying the same identity to the indicator of the
first $i<s$ nodes gives $A_i$. Every prefix divided difference of
that indicator has modulus at most $2^m/P_i$. Indeed a nonconstant
sublist straddles the cut. In the divided difference recursion, each
removal of an endpoint other than the two bordering the gap divides
by a span at least the corresponding capped factor of $P_i$.
Removing a bordering endpoint leaves constant data, whose positive
order differences vanish. The last two-point denominator is $d_i$.
Unused factors are at most one and there are at most $2^m$ terms.
Cauchy--Schwarz proves \eqref{eq:cuts}.

Balance each block by adding the missing mass at its last node, and
match in increasing order. The mass crossing gap $i$ is $|A_i|$.
Remove pairs using the added mass, paying at most $|A_s|$ for the
new unmatched mass. By convexity the movement cost is bounded by
$m^{m-2}\sum_{i<s}|A_i|d_i^{m-1}$, and $d_i^{m-1}\le P_i$.
Summing by channel and applying Cauchy--Schwarz gives \eqref{eq:partial}.
For a unit interval complete any partial matching at no increase in
cost, restoring cancelled common mass at its original locations.
\end{proof}

\begin{corollary}\label{cor:fourier}
For $K(x)(u)=e^{iux}$ in $L^2(J_0)$ on any fixed bounded interval
$J_0$ of positive length and any support of at most $m$ nodes in
$\R$, the lower bound in Theorem~\ref{th:inverse} holds with
$a=a(m,J_0)>0$. For $m=2k$, no smaller positive transport power in
\eqref{eq:partial} works uniformly even for differences of two
$k$-atomic probabilities on a unit interval.
\end{corollary}
\begin{proof}
If the assertion failed, pass to a sequence with the same block
sizes. Pass further so that every interblock distance stays bounded or
diverges. Group blocks at bounded distance, translating each group
to place its first node at zero. Along a subsequence all translated
nodes converge. Within a group the divided differences converge
smoothly in $u$, including at coincidences, by the simplex integral
formula
\[
 K[x_1,\ldots,x_i](u)
   =(iu)^{i-1}\int_{\Delta_{i-1}}e^{iu\sum t_l x_l}\,dt ,
\]
with simplex volume $1/(i-1)!$ in barycentric coordinates. This
formula follows by induction, integrating the derivative along the
segment varying the first and last barycentric coordinates.
The limiting prefixes in a block form a basis of the exponential
polynomials $u^h e^{iuy}$ at its distinct limiting nodes $y$,
$0\le h<$ their respective multiplicities. Indeed Hermite interpolation
converts the jets to Newton coefficients by an invertible change of
basis, also at repeated nodes by continuity. The distinct blocks
have disjoint limiting nodes. These exponential polynomials are
independent on an interval, as one sees by applying the product of
the annihilating differential operators of all other frequencies.
Across divergent groups the Gram entries vanish by integration by parts
in the relative translation phase. Thus the limiting Gram matrix is
positive definite, a contradiction.

For sharpness take the positive and negative parts of
\[2^{2-m}\sum_{i=0}^{m-1}(-1)^i\binom{m-1}i\delta_{i\epsilon}.\]
Each part is a probability and any matching costs at least
$\epsilon^p$ for exponent $p$. The Fourier norm is $O(\epsilon^{m-1})$
by the binomial theorem.
\end{proof}

For a triple with gaps $\epsilon\ll d<1$, the two factors in
\eqref{eq:cuts} are $\epsilon d$ and $d^2$. The bound on the total
weight of the close pair therefore remains effective as the first
gap disappears. For a continuous nonnegative frequency weight positive on an open interval, restrict to a compact subinterval on which it is bounded below.

\section{The transport bound}

For an interval $I=[T,T+H]$ and $L=\log H$, define
\[
 \|\nu\|_{I,L}=\sup\left\{\left|\int_I f\,d\nu\right|:
          |f|\le1,\quad |f(x)-f(y)|\le L|x-y|\right\}
\]
using real test functions and real locally finite signed measures.
For the difference of two multisets any partial matching in $I$ costs
at least this norm if each unmatched point costs one and a matched
pair costs $L|x-y|$. Multiplicities are retained.

For a centered unitary cuspidal representation $\pi$ of
$\GL_n(\A_\Q)$ set
\[
 Z_\pi(s)=\sum_\gamma\delta_{\gamma+s},
 \qquad \Lambda(1/2+i\gamma,\pi)=0,
\]
where the sum runs over the full completed zero divisor. Centering
means triviality on the positive real central scalars at infinity.
We use the critical line and temperedness of
\cite[Theorems 1.1 and 1.2]{OVII}, and tensor products from
\cite[Theorems 1.1 and 1.2]{OVIII}. In particular the ordinates
are real. Let $T$ tend to infinity and
\[
                  (\log T)^3\le H\le T .
\]

\begin{theorem}\label{th:main}
Let $(\pi_j,a_j)$ be $r\le H^{1/64}$ distinct pairs of a centered cusp
form and a label $a_j\in\{-1,0,1\}$. Assume ranks bounded by $d$ and
analytic conductors at zero of the forms and their pair products
$\pi_i\boxtimes\pi_j^\vee$ bounded by $H^A$, for fixed $d,A$.
For each pair choose either
\[
 D_j=Z_{\pi_j}(s_j),\quad b_j=1,
 \]
or
\[
 D_j=Z_{\pi_j}(s_j)-Z_{\pi_j}(s'_j),\quad
 b_j=\min(1,L|s_j-s'_j|),
\]
where all shifts for that pair lie within $1/4$ of $a_j$.
There is an absolute $c>0$ such that, uniformly for real $w_j$,
\begin{equation}\label{eq:transport}
 \left\|\sum_{j=1}^r w_jD_j\right\|_{I,L}
 \ \ge\ cHL\left(\sum_{j=1}^r |w_j|^2 b_j^2\right)^{1/2}
\end{equation}
for sufficiently large $T$ depending only on $A,d$.
\end{theorem}

We take analytic conductor in the convention
$Q\prod_\ell(3+|\mu_\ell|)$ for finite conductor $Q$ and gamma
factors $\Gamma_\R(s+\mu_\ell)$, multiplying over constituents.
All fixed finite lists satisfy the conductor hypothesis eventually.
For $H=T$ one fixed form has $O(T\log T)$ zeros in the window.
Translating by $u$ costs at most $O(T\log T\min(1,L|u|))$
away from the endpoints by matching corresponding zeros. The lower
bound has this same dependence even for infinitesimal translations.
Discarding unmatched points at the endpoints in this upper bound
can be made precise by applying a smooth cutoff, as in Section~\ref{sec:cut}.

Bombieri and Perelli \cite{BP} proved positive-proportion results
for distinct zeros under orthogonality and density assumptions.
A counting bound for unequal multiplicities alone permits every
discrepant zero to have a partner arbitrarily close by. Theorem
\ref{th:main} imposes a cost on all such matchings simultaneously.
We use the explicit formula and short Dirichlet polynomials as in
\cite{RS,HR}. A one-sided frequency interval permits complex tests
before taking the real part. Dividing differences before estimating
the prime sum retains the microscopic dependence on the shifts.

\section{The prime energy}

Choose a fixed nonzero smooth real function $g$ supported inside
$(1/8,1/5)$, and set
\[
 h(x)=\frac1{2\pi}\int g(u)e^{iux}\,du,\qquad
 u_n=\log n/L.
\]
Thus $h$ is Schwartz and $\int h=0$. We may discard indices with
$b_j=0$ and work with
$\sum c_jD_j/b_j$, $\sum|c_j|^2=1$. Define
\[
 B_j(u)=e^{iLs_ju}
 \quad\text{or}\quad
 B_j(u)=\frac{e^{iLs_ju}-e^{iLs'_ju}}{b_j}
\]
as appropriate. The factors are bounded on $\supp g$, even as the
shifts coalesce. Write $A_j(p^k)$ for the sum of the $k$th powers
of the local reciprocal roots at $p$. They satisfy $|A_j(p^k)|\le d$.
With $\Lambda_0$ the von Mangoldt function, put
\[
 P(t)=\sum_{n=p^k}
   \frac{\Lambda_0(n)g(u_n)}{L\sqrt n}
      \left(\sum_j c_j A_j(n) B_j(u_n)\right)n^{-it}.
\]
Use $J=[T+H/3,T+2H/3]$ and normalized Lebesgue norms on $J$.

\begin{lemma}\label{lem:energy}
There is an absolute $\sigma_*>0$ depending only on $g$ such that
\[
 \|P\|_2^2=\sigma^2+o(1),\qquad
 \|P\|_4^4\le 2\sigma^4+o(1),
\]
where
\[
 \sigma^2=\sum_j |c_j|^2\int u|g(u)B_j(u)|^2\,du\ge\sigma_*^2.
\]
\end{lemma}
\begin{proof}
We detail the uniformity in the family. For $Y$ between
$H^{1/8}/2$ and $H^{1/5}$, a smooth weight $W$ supported in
$[1/2,2]$ with bounded derivatives, and $|v|\le3$, one has
\begin{align*}
 &\sum_p(\log p) A_i(p)\overline{A_j(p)}\,p^{iv} W(p/Y)\\
 &\qquad =\mathbf1_{\pi_i\simeq\pi_j}
        \int_0^\infty x^{iv}W(x/Y)\,dx
        +O_{A,d,W}(\sqrt Y\log^2 H).
\end{align*}
Indeed the tensor product of the two compact parameters decomposes
into centered cuspidal parameters, with the trivial parameter occurring
by Schur's lemma precisely with the indicated multiplicity.
Mellin inversion of the logarithmic derivative gives the displayed
pole term. The critical-line sum is $O(\sqrt Y\log H)$ since the
Mellin transform decays rapidly and the number of zeros per unit
interval at height $u$ is $O_{A,d}(\log(H(2+|u|)))$. This last
bound also follows by taking real parts of the completed Hadamard
logarithmic derivative at $2+iu$, using the functional equation to
cancel the constant and Stirling's formula for the gamma factors.
The remaining contour can be placed at real part $-1/4$ by the
functional equation. The tempered archimedean shifts have real parts
in nonnegative half-integers, so crossed gamma poles contribute
$O_d(1)$ and the new integral is $O(Y^{-1/4}\log H)$. Higher powers
cost $O_d(\sqrt Y\log^2 Y)$. At the $O_{A,d}(\log H)$ ramified primes
the discrepancy in the prime contribution is $O_{A,d}(\log^2 H)$.
These estimates use only finitely many seminorms of $W$.

On a smooth dyadic partition apply this formula with the second
factor $(\log p)|g(u_p)|^2/(L^2p)$ in the weight. Expand $B_i\overline
{B_j}$ into boundedly many phases $p^{iv}$ times smooth functions
of $u_p$ of bounded derivatives on the support. For differences with
$L|s-s'|<1$ this uses
\[
 \frac{e^{iLsu}-e^{iLs'u}}{L|s-s'|}
 =i\operatorname{sgn}(s-s')u
       \int_0^1 e^{iL(s'+y(s-s'))u}\,dy.
\]
Summing errors gives $O_{A,d,g}(H^{-1/16}\log^3 H)$ per entry.
The main integral for equal forms is
$\int u|g(u)|^2 B_i(u)\overline{B_j(u)}\,du$.
Different labels on the same form are separated by at least $1/2$
in shift, so integration by parts gives $O_g(L^{-2})$ for such
off-diagonal entries. Each row has at most two of them. The other
errors are multiplied by at most $(\sum |c_j|)^2\le r$.
Thus the sum of squared prime coefficients is $\sigma^2+o(1)$.
The lower bound for a difference follows since
\[
 v\longmapsto\int u|g(u)|^2
       \frac{|1-e^{ivu}|^2}{\min(1,|v|)^2}\,du
\]
has a positive limit at zero, is positive elsewhere, and tends to $2\int u|g(u)|^2\,du$ at infinity.

For any polynomial of length $N$ the normalized mean square differs
from the sum of squared coefficients by at most
$O(N\log(2N)/H)$ times that sum. Expand the square and use
$|\log(n/m)|^{-1}\le N/|n-m|$ followed by $2|ab|\le |a|^2+|b|^2$.
Apply this to the prime polynomial and its square. Unique factorization
bounds the coefficient energy of the square by twice the squared
energy. The higher powers in $P$ have coefficient energy
$O_d(rH^{-1/16}\log^2 H)$ by dyadic counting. The energy of their
square is at most the square of this bound times $H^{o(1)}$ by
Cauchy--Schwarz over divisors and the elementary divisor bound.
All squared polynomials have length at most $H^{2/5}$. This proves
both moment assertions.
\end{proof}

\section{From frequency to transport}\label{sec:cut}

Choose $0\le\chi\le1$ smooth, compactly supported in $(0,1)$ and
one on $[1/4,3/4]$. Write $\chi_I(x)=\chi((x-T)/H)$ and let
$\nu=\sum c_jD_j/b_j$. For $t\in J$ set
\[
                    F(t)=\int\chi_I(x)h(L(x-t))\,d\nu(x).
\]

\begin{lemma}\label{lem:explicit}
Uniformly in the choices of Theorem~\ref{th:main},
$\|F+P/(2\pi)\|_1=o(1)$ on $J$.
\end{lemma}
\begin{proof}
First omit $\chi_I$. The explicit formula \cite{RS} for the translated
test $h(L(\cdot+s-t))$ has only the positive frequency prime sum
since $\widehat h=g$ vanishes on $(-\infty,0]$. It is
$-P/(2\pi)$ after taking the indicated linear combination. The
conductor term vanishes. For the trivial representation, the two
pole evaluations are negligible by repeated integration by parts in
the definition of $h$, which gives
$O_N(H^{1/10}(LT)^{-N})$ also for $h'$ at the shifted pole arguments.

For the gamma terms, each logarithmic derivative $G(y)$ on the
critical line has
$|G'(y)|\ll(1+|y+\Im\mu|)^{-1}$ by the trigamma expansion and
temperedness. After scaling, use $\int h=0$ to subtract
$G(t-s)$ inside $L^{-1}\int h(v)G(t-s+v/L)\,dv$.
The integral of $|G'|$ over any interval of length $H$ is
$O(\log(2H))$. The mean absolute gamma error on $J$ is consequently
$O_d(\log(2H)/(HL^2))$. For a normalized small difference use
$h'$ in place of $h$ and average over the intervening shifts. All
errors remain negligible after multiplying by $\sqrt r$.

To restore the cutoff, points where $1-\chi_I$ or its derivative
is nonzero have distance at least $H/12$ from $J$. For a small
difference, differentiate
$(1-\chi_I(x))h(L(x-t))$ and divide by $L$ before summing. The
same Schwartz tail bound applies to both terms. By the unit-interval
zero bound the lost terms are
$O_{A,d,N}(\sqrt r\,H^{-N}\log(TH))$ for every $N$ after increasing
the decay order. The lower bound on $H$ makes this $o(1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
By H\"older's inequality and Lemma~\ref{lem:energy},
\[
 \|P\|_1\ge\|P\|_2^3/\|P\|_4^2\ge\sigma_*/\sqrt2-o(1).
\]
Hence $\int_J |F(t)|\,dt\gg H$. Take
$\theta(t)=\overline{F(t)}/|F(t)|$ where $F(t)\ne0$ and zero elsewhere.
The real function
\[
   f(x)=L\chi_I(x)\Re\int_J\theta(t)h(L(x-t))\,dt
\]
has absolute value at most $\|h\|_{L^1(\R)}$ and Lipschitz constant
at most \[
 L\|h'\|_{L^1(\R)}+ H^{-1}\|\chi'\|_\infty\|h\|_{L^1(\R)}.
\]
Its pairing with $\nu$ is $L\int_J |F|$. Divide by a fixed constant
and undo the normalization. This proves \eqref{eq:transport}.
\end{proof}

The proof also bounds $\|\chi_I\nu\|_{I,L}$ from below by the same
argument without the cutoff on the dual function. For a single
difference with $H=T$, testing against $\chi_I f$ extended by zero
and summing over corresponding zeros gives the matching upper bound
$O_\pi(TL\min(1,L|s-s'|))$ because the extended test has Lipschitz
constant $O(L)$.

\section{Poles with unknown orientation}

Paper XX \cite[Theorem 1.1]{OXX} constructs, for each rank bound,
one smooth quartic whose height zeta function contains one vertical
line for each centered representation. Its ordinate multiset, with
pole orders, is
\[
                M_\pi=Z_\pi(1)+Z_{\pi^\vee}(-1),
\]
by the functional equation. Its theorem on recovery from one line
allows $o(T)$ changes through $T$. The following bound uses the
ordinates alone, ignoring the real coordinates of the lines.

\begin{corollary}\label{result:4}
For distinct centered forms $\pi_1,\ldots,\pi_m$ satisfying the
conductor and rank bounds above together with their duals, and
$2m\le H^{1/64}$,
\[
           \left\|\sum v_i M_{\pi_i}\right\|_{I,L}
                \ge c\sqrt2 HL\|v\|_2 .
\]
In particular two lines cannot both explain observations obtained
from each at cost less than $cHL$, counting all insertions and
deletions and charging $L$ per unit displacement.
\end{corollary}
\begin{proof}
All $2m$ pairs are distinct, including when two forms are dual or
one is self-dual. Apply the theorem and then the triangle inequality.
\end{proof}

For $H=T$ the budget has the same order as the number of poles on a
fixed line. For a finite list one may compute the minimum partial
matching cost directly. Sort each multiset. Crossed matches can be
uncrossed since absolute distance is a Monge cost. The optimal prefix
cost for lengths $i,j>0$ is the minimum of the costs for $(i-1,j)$
and $(i,j-1)$ each increased by one, and the cost for $(i-1,j-1)$
increased by $L|x_i-y_j|$. Initial costs along each axis are the
prefix lengths. Thus the spacing-sensitive test takes quadratic time
and linear storage.

\section{Unseparated translates}

Use distinct centered forms $\pi_j$ with the rank and conductor bounds
of Theorem~\ref{th:main}, and $r\le H^{1/64}$ such forms. Let $\eta_j$
be arbitrary signed measures on $[-2L,2L]$ with at most $m$ atoms each,
where $m\ge2$ is fixed. The shift represented by $x$ is $x/L$.

\begin{theorem}\label{th:arcl}
For $Y=\sum_j\int Z_{\pi_j}(x/L)\,d\eta_j(x)$, the conclusions
\eqref{eq:cuts} and \eqref{eq:partial} hold with $\|Y\|/a$ replaced
by $\|Y\|_{I,L}/(HL)$ and constants depending only on $m$, for all
sufficiently large $T$ depending on $A,d,m$.
\end{theorem}
\begin{proof}
Expand the data in Newton coefficients as before and normalize their
sum of squares to one. In Lemma~\ref{lem:energy} use one term per
prefix, coefficient $z_{A,i}$ and factor $B_{A,i}(u)$ given by the
simplex integral above. The main energy is now
\[
 \sum_j\int u|g(u)|^2
       \left|\sum_{A\ \mathrm{in}\ j}\sum_i z_{A,i}B_{A,i}(u)\right|^2du .
\]
It is bounded above and away from zero by the integral formula and
Corollary~\ref{cor:fourier}. For clarity, the smooth prime estimate
in that lemma is unchanged with $|v|\le4$ by the identical Mellin
bound. Each entry uses its integral over two simplices, with
additional factors $(iu)^h$ of degree at most $2m-2$ and phases
$p^{iv}$ for $|v|\le4$. Thus the total error is
$O_{A,d,m,g}(mrH^{-1/16}\log^3 H)$. The higher powers and fourth
moment estimates follow with the same replacement of $r$ by $mr$.
For Lemma~\ref{lem:explicit} apply the simplex formula to the
translated cutoff test in the shift variable $x$. Each derivative
of order $h\le m-1$ replaces the Schwartz kernel by its $h$th
derivative, or places derivatives on the cutoff with factors
$(HL)^{-1}$. The gamma argument still uses zero integral and the
pole and cutoff tails still have arbitrary polynomial decay.
This proves the claimed lower bound for normalized coefficients
by the same real dual test. Applying the cut argument to these
coefficients proves both estimates.
\end{proof}

For instance if each form carries a probability on at most $k$ shifts
in one common interval of length $1/L$, any two explanations within
$\epsilon HL$ of the same data satisfy
$\sum_j W_{2k-1}(\eta_j^{(1)},\eta_j^{(2)})^{4k-2}\ll_k\epsilon^2$
in scaled coordinates. The constant is independent of the number of
forms.

\section*{The bandwidth cost of arbitrarily many clusters}

Corollary~\ref{cor:fourier} fixes the total number of nodes.
For a planar comparison with the multivariate singular value bounds
of W.~Li (arXiv:2407.10313), fix only the local count $m\ge2$.
Write $\eta=\sum_A\eta_A$ for a finite sum of signed measures, each
on at most $m$ points in a set $A\subset\R^2$ of diameter at most
one, with $\operatorname{dist}(A,B)\ge1$ for distinct sets.  Use
Euclidean distance in $\mathcal C_p$.  Let $R_m$ be the infimum of
radii $R$ for which, uniformly over all such families,
\[
 \sum_A \mathcal C_{m-1}(\eta_A)^2
 \le C_{m,R}\frac{1}{\pi R^2}\int_{|u|\le R}
 \left|\int e^{iu\cdot x}\,d\eta(x)\right|^2\,du ,
\]
where the integral on the right is a disk average.

\begin{slateconjecture}
There is an absolute $C$ such that
\[
 \pi^2(m^2+1)\le R_m^2\le \pi^2m^2+C\qquad(m\ge2).
\]
\end{slateconjecture}

The test geometry is a square lattice of spacing tending to one,
with $m$ points coalescing horizontally at each site.  The limiting
jets suggest looking for $m$ horizontal frequency representatives
modulo $2\pi$ even at a vertical offset of $\pi$.  The conjecture
allows arbitrary orientations and irregular arrays with only bounded
additional cost in squared radius.

\begin{slatequestion}
For $R>R_m$ and supports in $[-D,D]^2$, $D\ge1$, can the disk
average be replaced by an average over $O_{m,R}(N\log(2D))$
independent uniform frequencies with probability at least $0.99$,
simultaneously for all mixtures of at most $N$ clusters, with a
constant depending only on $m,R$?
\end{slatequestion}

\newpage
\begin{slatequestion}
In Theorem~\ref{th:arcl}, can the cap of $m$ atoms per form be
replaced by $m$ atoms per block in the original unit-gap partition,
with the same rank, conductor and channel hypotheses, so that
\[
 \sum_{j,A}\mathcal C_{m-1}(\eta_j|_A)^2
 \ll_m \frac{\|Y\|_{I,L}^2}{(HL)^2}?
\]
Here a single form may carry order $\log H$ distinct shifts.  The
fixed prime band in Lemma~\ref{lem:energy} then probes only a
fraction of the frequencies suggested by a nearly periodic array.
\end{slatequestion}

\end{document}